\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb}
\usepackage[margin=27mm]{geometry}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\supp}{supp}

\title{Consecutive factorization lengths and~maximal~elasticity}
\author{Wenkai Yang}
\address{Center for Combinatorics\\
Nankai University\\
Tianjin 300071, P.R. China}
\email{9820250116@nankai.edu.cn}

\date{}

\begin{document}
\begin{abstract}
Let $G$ be a noncyclic finite abelian group with $\exp(G)>2$ and let $U$ be a minimal zero-sum sequence of maximum length over $G$.
In 2018, Geroldinger and Zhong conjectured that $\Delta_\rho(G)=\{1\}$ and proved this for groups of rank two.
Bashir, Geroldinger and Zhong conjectured that there exists a zero-sum sequence over $\supp(U(-U))$ with factorizations of lengths $k$ and $k+1$ for some $k\in\mathbb N$.
We prove this for $k=3$ and, if $G$ is a $p$-group, also for $k=2$.
This settles both conjectures.
\end{abstract}

\maketitle

\section{Introduction}

In 1960, Carlitz \cite{Carlitz} proved that in the ring of integers of an algebraic number field all factorizations of each nonzero nonunit into irreducibles have the same length if and only if the class number is at most two.
For class numbers greater than two, we study the structure of sets of lengths with maximal elasticity.

Let $a$ be a nonzero nonunit in the ring of integers.
The classes of the prime ideals in the factorization of $(a)$, counted with multiplicity, form a zero-sum sequence over the ideal class group.
A product of prime ideals is principal if and only if the corresponding classes sum to zero.
Thus $a$ has a factorization of length $k$ if and only if this sequence is a product of $k$ minimal zero-sum sequences \cite{Ger16,GGZ}.

Let $G$ be a finite abelian group with $|G|\ge 3$.
A sequence $S=g_1\cdot \ldots \cdot g_\ell$ over $G$ is unordered and repetitions are allowed.
Let $|S|=\ell$, $\sigma(S)=\sum_{i=1}^{\ell}g_i$, $\supp(S)=\{g_1,\ldots,g_\ell\}$ and $-S=(-g_1)\cdot \ldots \cdot(-g_\ell)$.
We denote the empty sequence by $1$ and the subsequence relation by $T\mid S$.
For $T\mid S$, let $ST^{-1}$ denote the complementary sequence.
For a homomorphism $\varphi$ on $G$, let $\varphi(S)=\varphi(g_1)\cdot \ldots \cdot\varphi(g_\ell)$.
For integers $a\le b$, let $[a,b]=\{a,a+1,\ldots,b\}$.

A sequence $S$ is a zero-sum sequence if $\sigma(S)=0$.
A nonempty zero-sum sequence is minimal if no nonempty proper subsequence has sum zero.
The Davenport constant $\mathsf D(G)$ is the maximum length of a minimal zero-sum sequence over $G$.
If $S$ has no nonempty zero-sum subsequence, we call $S$ zero-sum free.
Then $S\cdot(-\sigma(S))$ is minimal zero-sum, since any nonempty zero-sum subsequence has the form $T\cdot(-\sigma(S))$ with $T\mid S$ and $\sigma(ST^{-1})=0$, whence $T=S$.
Thus $|S|\le\mathsf D(G)-1$.

For a nonempty zero-sum sequence $S$, let $\mathsf L(S)$ be the set of all $k\in\mathbb N$ such that $S$ is a product of $k$ minimal zero-sum sequences.
The elasticity of $\mathsf L(S)$ is $\max\mathsf L(S)/\min\mathsf L(S)$.
The maximal elasticity is $\mathsf D(G)/2$ for the block monoid of zero-sum sequences over $G$ \cite[Lemma 3.2]{GZ} and for rings of integers with ideal class group $G$ \cite{Narkiewicz,Steffan,Valenza}.
For each minimal zero-sum sequence $U$ of length $\mathsf D(G)$, the set $\mathsf L(U(-U))$ attains this maximum, since $U(-U)$ factors into two minimal zero-sum sequences and also into $\mathsf D(G)$ pairs $g(-g)$.

In 2018, Geroldinger and Zhong \cite[Definition 2.1(ii)]{GZ} introduced $\Delta_\rho(G)$ to study long arithmetical progressions in sets of lengths with maximal elasticity.
A positive integer $d$ belongs to $\Delta_\rho(G)$ if for every $k\in\mathbb N$ there exist a nonempty zero-sum sequence $S$ over $G$ and an integer $y$ with
\[
\frac{\max\mathsf L(S)}{\min\mathsf L(S)}=\frac{\mathsf D(G)}2
\quad\text{and}\quad
y+\{0,d,\ldots,kd\}\subseteq\mathsf L(S)\subseteq y+d\mathbb Z.
\]

For $|G|>4$, Geroldinger and Zhong \cite[Conjecture 3.20]{GZ} conjectured that $\Delta_\rho(G)=\{1\}$ if and only if $G$ is neither cyclic nor an elementary $2$-group.
The conjecture was stated for transfer Krull monoids over $G$, which have the same system of sets of lengths as the block monoid over $G$ \cite{Ger16,GGZ}.
Geroldinger and Zhong proved the necessity of both restrictions \cite[Theorems 3.13 and 3.14]{GZ}.
Bashir, Geroldinger and Zhong \cite[Corollary 2.3]{BGZ} showed that if $\Delta_\rho(G)=\{1\}$, then there exists an integer $b\ge 0$ depending only on $G$ such that every set of lengths $L$ with maximal elasticity contains all integers from $\min L+b$ to $\max L-b$.

Suppose now that $G$ is noncyclic and $\exp(G)>2$.
In 2021, Bashir, Geroldinger and Zhong \cite[Conjecture 1.1]{BGZ} conjectured that for every minimal zero-sum sequence $U$ of length $\mathsf D(G)$ there exists a zero-sum sequence $S$ over $\supp(U(-U))$ with $\{k,k+1\}\subseteq\mathsf L(S)$ for some $k\in\mathbb N$.
The condition $\supp(S)\subseteq\supp(U(-U))$ allows multiplicities in $S$ to exceed those in $U(-U)$.
By Lemma~\ref{lem:gz}, the conjecture of Bashir, Geroldinger and Zhong is equivalent to $\Delta_\rho(G)=\{1\}$.

The inverse problem for the Davenport constant asks for the structure of all minimal zero-sum sequences of length $\mathsf D(G)$ \cite{GGsurvey}.
Gao and Geroldinger \cite{GG99,GG02} studied the orders and multiplicities of the elements of long minimal zero-sum sequences.
In rank two, Geroldinger and Zhong \cite[Lemma 3.6 and Theorem 3.7]{GZ} used the classification of minimal zero-sum sequences of maximum length \cite{GG03,GGG,Gry,Reiher,Schmid2} to prove $\Delta_\rho(G)=\{1\}$.
In higher rank, $\supp(U)$ need not contain an element of order $\exp(G)$ \cite[Theorem 1.1]{GQW}.
Without classifying the sequences $U$, Bashir, Geroldinger and Zhong \cite[Theorems 1.2 and 2.2]{BGZ} proved both conjectures for several families, including all noncyclic groups with $\exp(G)\in[3,11]\setminus\{8\}$.

We prove that $k=3$ suffices for every $G$ and $U$ in the conjecture of Bashir, Geroldinger and Zhong.
The proof does not require the value of $\mathsf D(G)$ or an element of order $\exp(G)$ in $\supp(U)$.

\begin{theorem}\label{thm:main}
Let $G$ be a finite abelian group which is neither cyclic nor an elementary $2$-group.
For every minimal zero-sum sequence $U$ over $G$ of length $\mathsf D(G)$, there exists a zero-sum sequence $S$ over $\supp(U(-U))$ such that $\{3,4\}\subseteq\mathsf L(S)$.
\end{theorem}

If $G$ is a $p$-group satisfying the hypotheses of Theorem~\ref{thm:main}, Theorem~\ref{thm:p} also yields a zero-sum sequence $S'$ over $\supp(U(-U))$ with $\{2,3\}\subseteq\mathsf L(S')$.
Since a minimal zero-sum sequence has no factorization of length greater than one, $2$ is the smallest possible value of $k$.
Even for $G=C_p^r$ with $p\ge 5$ prime and $r\ge 2$, the sequence $U(-U)$ itself need not have a factorization of length $3$ \cite[Remark 2.4(1)]{BGZ}.

For $X\subseteq G$, let $\Delta(X)$ be the set of all positive differences between consecutive elements of $\mathsf L(S)$ as $S$ ranges over the nonempty zero-sum sequences over $X$.
Geroldinger and Zhong \cite[Corollary 3.3(ii)]{GZ} expressed $\max\Delta_\rho(G)$ in terms of these differences.

\begin{lemma}\label{lem:gz}
Let $G$ be a finite abelian group with $|G|\ge 3$.
Then $\max\Delta_\rho(G)$ is the maximum of $\min\Delta(\supp(U(-U)))$ over all minimal zero-sum sequences $U$ over $G$ of length $\mathsf D(G)$.
\end{lemma}

\begin{corollary}\label{cor:rho}
If $G$ is a finite abelian group which is neither cyclic nor an elementary $2$-group, then $\Delta_\rho(G)=\{1\}$.
\end{corollary}
\begin{proof}
Let $U$ be a minimal zero-sum sequence over $G$ of length $\mathsf D(G)$.
By Theorem~\ref{thm:main}, there exists a zero-sum sequence $S$ over $\supp(U(-U))$ with $\{3,4\}\subseteq\mathsf L(S)$.
Since $3$ and $4$ are consecutive integers, $1\in\Delta(\supp(U(-U)))$ and hence $\min\Delta(\supp(U(-U)))=1$.
By Lemma~\ref{lem:gz}, $\max\Delta_\rho(G)=1$, whence $\Delta_\rho(G)=\{1\}$.
\end{proof}

Under the hypotheses of Corollary~\ref{cor:rho}, we also have $\min\Delta(\supp(S))=1$ whenever $\mathsf L(S)$ has maximal elasticity.
Indeed, by \cite[Lemma 3.2(i)]{GZ}, $S$ factors both into minimal zero-sum sequences of length $\mathsf D(G)$ and into pairs $g(-g)$.
For each minimal zero-sum factor $U$ of length $\mathsf D(G)$ we thus have $\supp(U(-U))\subseteq\supp(S)$, whence $1\in\Delta(\supp(S))$ by Theorem~\ref{thm:main}.

In Section~\ref{sec:representations} we construct factorizations of lengths $3$ and $4$ from a pair $x\in\supp(U)$ and $Y\subseteq\supp(U)$ satisfying the hypotheses of Lemma~\ref{lem:intersection} with $X=\supp(U(-U))$.
Section~\ref{sec:length} shows that the absence of such a pair implies $|U|<\mathsf D(G)$.
For $p$-groups the group algebra argument in Section~\ref{sec:pgroups} yields such a pair with $x\in\langle Y\rangle$ and hence the lengths $2$ and $3$.

\section{Two representations and two factorizations}\label{sec:representations}

Geroldinger and Zhong \cite[Lemma 3.10]{GZ} considered a nonzero multiple of a support element in the direct sum of cyclic subgroups generated by other support elements.
We use successive quotients to represent the multiple and its negative even for dependent generators.

\begin{lemma}\label{lem:intersection}
Let $X=-X\subseteq G\setminus\{0\}$, let $x\in X$ and let $Y\subseteq X$.
Suppose that $|\langle x\rangle\cap\langle Y\rangle|>2$ and that
\[
\langle x\rangle\cap\langle Y\rangle\ne\langle x\rangle\cap\langle y\rangle\quad\text{for every }y\in Y.
\]
Then there exists a zero-sum sequence $S$ over $X$ such that $\{3,4\}\subseteq\mathsf L(S)$.
If $2x\in\langle Y\rangle$, there also exists a zero-sum sequence $S'$ over $X$ such that $\{2,3\}\subseteq\mathsf L(S')$.
\end{lemma}
\begin{proof}
We first determine $\langle x\rangle\cap\langle Y\rangle$.
Let $a=\ord(x+\langle Y\rangle)$ in $G/\langle Y\rangle$.
For every integer $k$, we have $kx\in\langle Y\rangle$ if and only if $a\mid k$.
Hence $\langle x\rangle\cap\langle Y\rangle=\langle ax\rangle$ and $2ax\ne 0$.
Let $\{e_1,\ldots,e_t\}\subseteq Y$ be of minimum cardinality subject to $ax\in\langle e_1,\ldots,e_t\rangle$.
If $ax\in\langle y\rangle$ for some $y\in Y$, then $\langle ax\rangle\subseteq\langle x\rangle\cap\langle y\rangle\subseteq\langle x\rangle\cap\langle Y\rangle=\langle ax\rangle$, contrary to the hypothesis.
Thus $t\ge 2$ and $x\notin\langle e_i\rangle$ for every $i\in[1,t]$.
We may reorder the $e_i$ and replace any $e_i$ by $-e_i$, since $X=-X$.
After any such changes, all $e_i$ belong to $X$, and no proper subset of $\{e_1,\ldots,e_t\}$ generates a subgroup containing $ax$.

We next represent $ax$ and $-ax$ with multiplicities $b_i$ and $c_i$ of $e_i$ such that $b_i\ge c_i$.
Let $H_0=\{0\}$, $H_i=\langle e_1,\ldots,e_i\rangle$ and $m_i=\ord(e_i+H_{i-1})$ in $G/H_{i-1}$ for $i\in[1,t]$.
By the minimality of $t$, we have $e_i\notin H_{i-1}$ and hence $m_i>1$ for every $i$.
Since $ax\in H_t\subseteq\langle Y\rangle$, we have $\ord(x+H_t)\mid a$ and $a\mid\ord(x+H_t)$, whence $\ord(x+H_t)=a$.
Every $h\in H_t$ has a unique representation $h=\sum_{i=1}^t d_i e_i$ with $0\le d_i<m_i$.
Indeed, $H_t/H_{t-1}$ is cyclic of order $m_t$ with generator $e_t+H_{t-1}$, so $h-d_te_t\in H_{t-1}$ for exactly one $d_t\in[0,m_t-1]$.
Repeating the argument in $H_{t-1},\ldots,H_1$ determines $d_{t-1},\ldots,d_1$.
For $ax$ and $-ax$ these representations have the form
\begin{equation}\label{eq:representation}
ax=\sum_{i=1}^t b_i e_i,\qquad -ax=\sum_{i=1}^t c_i e_i,\qquad 1\le b_i,c_i<m_i\quad\text{for }i\in[1,t],
\end{equation}
where $b_i=0$ or $c_i=0$ would imply $ax\in\langle e_k:k\ne i\rangle$, contrary to the minimality of $t$.

We adjust the signs of the $e_i$ in the order $i=t,t-1,\ldots,1$.
Whenever $b_i<c_i$, we replace $e_i$ by $-e_i$ and recompute \eqref{eq:representation}.
Since no subgroup $H_k$ changes, the successive reductions for $k>i$ determine the same $b_k,c_k$ as before.
Modulo $H_{i-1}$ we have $b_i e_i\equiv(m_i-b_i)(-e_i)$ and $c_i e_i\equiv(m_i-c_i)(-e_i)$, since $m_i e_i\in H_{i-1}$.
The new multiplicities at position $i$ are therefore $m_i-b_i>m_i-c_i$.
Further sign changes at positions less than $i$ preserve this inequality, so $b_i\ge c_i$ for every $i$.

We may further assume that $b_1>c_1$.
Suppose that $b_1=c_1$.
Since $2ax\ne 0$, there exists a smallest $j\in[2,t]$ with $b_j>c_j$.
Then $2ax-\sum_{i=j+1}^t(b_i-c_i)e_i=(b_j-c_j)e_j\ne 0$, since $0<b_j-c_j<m_j\le\ord(e_j)$.
We move $e_j$ to the first position, keeping the other elements in their relative order, and relabel the elements.
We recompute $H_i,m_i,b_i,c_i$ in this order.
Since $H_j,\ldots,H_t$ are unchanged, so are $b_i,c_i$ for $i>j$.
Thus $2ax-\sum_{i=j+1}^t(b_i-c_i)e_i$ is unchanged, and the new $H_1$ is generated by the original $e_j$.
In the new order we therefore have
\[
0\ne\sum_{i=1}^j(b_i-c_i)e_i=2ax-\sum_{i=j+1}^t(b_i-c_i)e_i\in H_1.
\]
Reduction modulo $H_{j-1}$ yields $m_j\mid b_j-c_j$, whence $b_j=c_j$ since $|b_j-c_j|<m_j$.
Proceeding down to $i=2$, we obtain $b_i=c_i$ for $i\in[2,j]$.
Thus $(b_1-c_1)e_1\ne 0$, and $b_i\ge c_i$ still holds for every $i>j$.
Replacing $e_1$ by $-e_1$ if necessary, we obtain
\begin{equation}\label{eq:order}
b_1>c_1\quad\text{and}\quad b_i\ge c_i\quad\text{for }i\in[2,t].
\end{equation}

We next construct three minimal zero-sum sequences modulo $H_1$.
Let $\varphi\colon G\to G/H_1$ be the natural homomorphism and let
\[
T_1=(-x)^a\prod_{i=2}^t e_i^{b_i},\qquad
T_2=x^a\prod_{i=2}^t e_i^{c_i},\qquad
T_3=(-x)^{2a}\prod_{i=2}^t e_i^{b_i-c_i}.
\]
By \eqref{eq:representation}, $\sigma(T_1)=-b_1e_1$, $\sigma(T_2)=-c_1e_1$ and $\sigma(T_3)=-(b_1-c_1)e_1$.
Thus $\varphi(T_j)$ is a zero-sum sequence for $j\in[1,3]$.
Since $x\notin\langle e_1\rangle$ and $e_i\notin H_{i-1}$ for $i\ge 2$, we have $\supp(T_j)\cap H_1=\emptyset$.

We show that $\varphi(T_j)$ is minimal for every $j\in[1,3]$.
No nonempty subsequence $\prod_{i=2}^t e_i^{d_i}\mid T_j$ has sum in $H_1$.
Indeed, for the largest $i$ with $d_i>0$, reduction modulo $H_{i-1}$ would yield $m_i\mid d_i$, contrary to $0<d_i<m_i$ by \eqref{eq:representation} and \eqref{eq:order}.
Suppose that for some $j\in[1,3]$ a nonempty proper subsequence $T\mid T_j$ satisfies $\sigma(T)\in H_1$.
Then $\sigma(T_jT^{-1})\in H_1$, so $T$ and $T_jT^{-1}$ each contain an element of $\{x,-x\}$.
All $e_i$ belong to $H_t$, and only one of $x,-x$ divides $T_j$ since $x\notin\langle e_i\rangle$ for all $i$ and $2x\ne 0$.
Reducing $\sigma(T)$ and $\sigma(T_jT^{-1})$ modulo $H_t$ and using $\ord(x+H_t)=a$, we see that the number of factors from $\{x,-x\}$ in each of $T$ and $T_jT^{-1}$ is a positive multiple of $a$.
Hence $j\notin\{1,2\}$, since $-x$ has multiplicity $a$ in $T_1$ and $x$ has multiplicity $a$ in $T_2$.
For $j=3$ the multiplicity of $-x$ in $T_3$ is $2a$, so both $T$ and $T_3T^{-1}$ contain exactly $a$ factors $-x$.
Thus $T=(-x)^a\prod_{i=2}^t e_i^{d_i}$ with $0\le d_i\le b_i-c_i$ for $i\in[2,t]$.
Since $\sigma(T)\in H_1$, we have $ax-\sum_{i=2}^t d_i e_i=d_1e_1$ for some $d_1\in[0,m_1-1]$.
Uniqueness in \eqref{eq:representation} implies $b_2=d_2\le b_2-c_2<b_2$, a contradiction.
Hence each $\varphi(T_j)$ is a minimal zero-sum sequence.

Finally, we extend each $T_j$ to two minimal zero-sum sequences over $X$.
Let $n=\ord(e_1)$, $k_1=b_1$, $k_2=c_1$ and $k_3=b_1-c_1$.
For $j\in[1,3]$, let $U_j=e_1^{k_j}T_j$ and $V_j=(-e_1)^{n-k_j}T_j$.
Since $\sigma(T_j)=-k_je_1$ and $ne_1=0$, we have $\sigma(U_j)=\sigma(V_j)=0$.
Let $W$ be a nonempty zero-sum subsequence of $U_j$ or $V_j$.
By \eqref{eq:representation} and \eqref{eq:order}, $1\le k_j<n=m_1$, so neither $e_1^{k_j}$ nor $(-e_1)^{n-k_j}$ has a nonempty zero-sum subsequence.
Hence the subsequence of all elements of $W$ in $G\setminus H_1$ is nonempty, divides $T_j$ and has sum in $H_1$.
Thus $T_j\mid W$ by the minimality of $\varphi(T_j)$.
If $W\mid U_j$, then $U_jW^{-1}\mid e_1^{k_j}$ and $\sigma(U_jW^{-1})=0$, whence $W=U_j$.
If $W\mid V_j$, then $V_jW^{-1}\mid(-e_1)^{n-k_j}$ and $\sigma(V_jW^{-1})=0$, whence $W=V_j$.
Thus $U_j$ and $V_j$ are minimal zero-sum sequences.

We now obtain the lengths $3$ and $4$ from $k_1=k_2+k_3$.
Both $U_1V_2V_3$ and $V_1U_2U_3\cdot(-e_1)^n$ equal $e_1^{k_1}(-e_1)^{2n-k_1}T_1T_2T_3$.
Since $(-e_1)^n$ is a minimal zero-sum sequence, we obtain the factorizations
\[
S=U_1 V_2 V_3=V_1 U_2 U_3\cdot(-e_1)^n
\]
of lengths $3$ and $4$.
If $2x\in\langle Y\rangle$, we also obtain the lengths $2$ and $3$.
Indeed, $a\mid 2$, so $a\in\{1,2\}$.
For $i\in[2,t]$, the multiplicity of $e_i$ in $T_2T_3$ is $c_i+(b_i-c_i)=b_i$.
Thus $T_2T_3=T_1(x(-x))^a$, and $k_2+k_3=k_1$ yields
\[
U_2U_3=U_1\cdot(x(-x))^a\qquad\text{and}\qquad V_2V_3=V_1\cdot(-e_1)^n\cdot(x(-x))^a.
\]
Since $x(-x)$ is a minimal zero-sum sequence, $\{2,3\}\subseteq\mathsf L(V_2V_3)$ if $a=1$ and $\{2,3\}\subseteq\mathsf L(U_2U_3)$ if $a=2$.
\end{proof}

\section{A length bound and the proof of Theorem~\ref{thm:main}}\label{sec:length}

Let $\mathcal H$ be a nonempty family of distinct cyclic subgroups of $G$.
For $\mathcal K\subseteq\mathcal H$, let $\sum\mathcal K=\sum_{K\in\mathcal K}K$, with $\sum\emptyset=\{0\}$.
We consider the following condition for $H\in\mathcal H$ and $\emptyset\ne\mathcal K\subseteq\mathcal H\setminus\{H\}$,
\begin{equation}\label{eq:intersection}
H\cap\sum\mathcal K=H\cap K\quad\text{for some }K\in\mathcal K.
\end{equation}

\begin{lemma}\label{lem:partition}
Suppose that all $H\in\mathcal H$ are nontrivial and that \eqref{eq:intersection} holds whenever $|H\cap\sum\mathcal K|>2$.
The relation $H\sim K$ defined by $H\cap K\ne\{0\}$ is an equivalence relation on $\mathcal H$.
Let $\mathcal H_1,\ldots,\mathcal H_s$ be its equivalence classes and let $G_i=\sum\mathcal H_i$ for $i\in[1,s]$.
For every $i\in[1,s]$ we have
\begin{enumerate}
\item $\bigcap_{H\in\mathcal H_i}H\ne\{0\}$.
\item For every $H\in\mathcal H_i$,
\begin{equation}\label{eq:cross}
G_i\cap\sum_{j\ne i}G_j=H\cap\sum_{j\ne i}G_j
\quad\text{and}\quad
\left|G_i\cap\sum_{j\ne i}G_j\right|\le 2.
\end{equation}
If \eqref{eq:intersection} holds for all $H,\mathcal K$, then $G_i\cap\sum_{j\ne i}G_j=\{0\}$.
\end{enumerate}
\end{lemma}
\begin{proof}
For each $H\in\mathcal H$, the subgroups $H\cap K$ with $K\in\mathcal H$ are linearly ordered by inclusion.
Indeed, suppose that $H\cap K_1$ and $H\cap K_2$ are incomparable.
Then $K_1,K_2\ne H$, both intersections are nontrivial and $H\cap(K_1+K_2)$ properly contains each of them.
Hence $|H\cap(K_1+K_2)|>2$, and \eqref{eq:intersection} with $\mathcal K=\{K_1,K_2\}$ yields a contradiction.
If $H\sim K_1$ and $H\sim K_2$, then after interchanging $K_1$ and $K_2$ if necessary, we have $\{0\}\ne H\cap K_1\subseteq H\cap K_2$.
It follows that $K_1\cap K_2$ contains $H\cap K_1$, proving transitivity.
Reflexivity follows from $H\ne\{0\}$, and symmetry follows from $H\cap K=K\cap H$.
For $H\in\mathcal H_i$, the smallest of the subgroups $H\cap K$ with $K\in\mathcal H_i$ is nontrivial and contained in every $K\in\mathcal H_i$, proving part~1.

For $H\in\mathcal H_i$ we show that $G_i\cap G'=H\cap G'$, where $G'=\sum_{j\ne i}G_j$.
Let $H\in\mathcal K\subseteq\mathcal H_i$ and $K\in\mathcal H_i\setminus\mathcal K$.
Then
\[
K\cap\Big(\sum\mathcal K+G'\Big)=K\cap\sum\mathcal K.
\]
Since $K,H\in\mathcal H_i$, we have $\{0\}\ne K\cap H\subseteq K\cap\sum\mathcal K\subseteq K\cap(\sum\mathcal K+G')$.
If $|K\cap(\sum\mathcal K+G')|\le 2$, all three intersections have order two.
Otherwise \eqref{eq:intersection} applied to $K$ and the family $\mathcal K\cup\bigcup_{j\ne i}\mathcal H_j$ yields $K\cap(\sum\mathcal K+G')=K\cap K'$ for some subgroup $K'$ in this family.
Since $K\cap K'\ne\{0\}$, we have $K'\in\mathcal H_i$ and hence $K'\in\mathcal K$.
Thus $K\cap(\sum\mathcal K+G')\subseteq K\cap\sum\mathcal K$ in both cases.

We can now remove $K$ from $K+\sum\mathcal K$ without changing the intersection with $G'$.
If $u+v\in G'$ with $u\in K$ and $v\in\sum\mathcal K$, then $u=(u+v)-v\in K\cap(\sum\mathcal K+G')\subseteq\sum\mathcal K$.
Hence $u+v\in(\sum\mathcal K)\cap G'$, proving $(K+\sum\mathcal K)\cap G'=(\sum\mathcal K)\cap G'$.
Removing the subgroups of $\mathcal H_i\setminus\{H\}$ one at a time, we obtain $G_i\cap G'=H\cap G'$.
If $s=1$, then $G'=\{0\}$.
If $s>1$ and $|H\cap G'|>2$, then \eqref{eq:intersection} with $\mathcal K=\bigcup_{j\ne i}\mathcal H_j$ yields $H\cap G'=H\cap K$ for some $K\in\mathcal K$.
But $H\cap K=\{0\}$ since $K\notin\mathcal H_i$, a contradiction.
Thus $|H\cap G'|\le 2$.
If $s>1$ and \eqref{eq:intersection} holds without restriction, then \eqref{eq:intersection} with $\mathcal K=\bigcup_{j\ne i}\mathcal H_j$ yields $H\cap G'=\{0\}$.
\end{proof}

\begin{lemma}\label{lem:length}
Suppose that \eqref{eq:intersection} holds for every $H\in\mathcal H$ and every nonempty $\mathcal K\subseteq\mathcal H\setminus\{H\}$.
Then every minimal zero-sum sequence $V$ over $\bigcup_{H\in\mathcal H}H$ satisfies $|V|\le\max_{H\in\mathcal H}|H|$.
\end{lemma}
\begin{proof}
We proceed by induction on $|G|$ and first reduce the proof to a single equivalence class.
The assertion holds if $|V|=1$, in particular if $|G|=1$.
Suppose that $|V|>1$.
Since $0\notin\supp(V)$, we may omit the trivial subgroup from $\mathcal H$.
Let $\mathcal H_i$ and $G_i$ for $i\in[1,s]$ be as in Lemma~\ref{lem:partition}.
By part~2 of Lemma~\ref{lem:partition}, $G_i\cap\sum_{j\ne i}G_j=\{0\}$ for every $i$, so $G_1+\cdots+G_s=G_1\oplus\cdots\oplus G_s$.
Every $g\mid V$ belongs to exactly one $G_i$ since $g\ne 0$.
In the direct sum, the equality $\sigma(V)=0$ implies that the subsequence over each $G_i$ has sum zero.
By minimality only one of these subsequences is nonempty, so $V$ is a sequence over $\bigcup_{H\in\mathcal H_i}H$ for some $i$.

We bound $|V|$ by passing to a quotient of $G$.
For any subgroup $K\subseteq\bigcap_{H\in\mathcal H_i}H$, the cyclic subgroups $H/K$ with $H\in\mathcal H_i$ satisfy \eqref{eq:intersection} in $G/K$.
Indeed, since all subgroups in $\mathcal H_i$ contain $K$, we have
\begin{equation}\label{eq:quotient}
(H/K)\cap\sum_{H'\in\mathcal K}(H'/K)=\Big(H\cap\sum\mathcal K\Big)/K
\end{equation}
for every $H\in\mathcal H_i$ and every nonempty $\mathcal K\subseteq\mathcal H_i\setminus\{H\}$.
By \eqref{eq:intersection}, there exists $H'\in\mathcal K$ with $H\cap\sum\mathcal K=H\cap H'$, so the intersection in \eqref{eq:quotient} equals $(H/K)\cap(H'/K)$.

We apply the induction hypothesis with $K=\bigcap_{H\in\mathcal H_i}H$, which is nontrivial by part~1 of Lemma~\ref{lem:partition}.
Let $\varphi\colon G\to G/K$ be the natural homomorphism.
Since $\varphi(V)$ has sum zero, there exists a factorization of $\varphi(V)$ into $\ell$ minimal zero-sum sequences over $\bigcup_{H\in\mathcal H_i}(H/K)$.
For each $K$-coset we partition the elements of $V$ in that coset according to the multiplicity of the coset in each of the $\ell$ factors.
This is possible since the sum of these multiplicities equals the number of elements of $V$ in the coset, counted with multiplicity.
We obtain $V=V_1\cdot \ldots \cdot V_\ell$ such that $\varphi(V_j)$ is the $j$-th factor for $j\in[1,\ell]$.
Since $|G/K|<|G|$, induction yields $|V_j|=|\varphi(V_j)|\le\max_{H\in\mathcal H_i}|H|/|K|$ for $j\in[1,\ell]$.

We show that $\ell\le |K|$.
Each $\sigma(V_j)$ belongs to $K$, and $\sum_{j=1}^{\ell}\sigma(V_j)=\sigma(V)=0$.
For every nonempty proper subset $J\subsetneq[1,\ell]$, the product $\prod_{j\in J}V_j$ is a nonempty proper subsequence of $V$, whence $\sum_{j\in J}\sigma(V_j)\ne 0$.
Thus the $\ell$ sums $\sum_{j=1}^k\sigma(V_j)$ with $0\le k<\ell$ are pairwise distinct, since equality for $k<k'<\ell$ would imply $\sum_{j=k+1}^{k'}\sigma(V_j)=0$.
Consequently $\ell\le |K|$ and
\[
|V|=\sum_{j=1}^\ell|V_j|\le\frac{\ell}{|K|}\max_{H\in\mathcal H_i}|H|\le\max_{H\in\mathcal H}|H|.
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We first show that $\langle\supp(U)\rangle=G$ and $\mathsf D(G)>\exp(G)$.
Let $X=\supp(U(-U))$, so that $X=-X$ and $0\notin X$.
For every $g\mid U$, the sequence $Ug^{-1}$ is zero-sum free of length $\mathsf D(G)-1$.
If $\langle\supp(U)\rangle\ne G$, let $h\in G\setminus\langle\supp(U)\rangle$.
A zero-sum subsequence of $Ug^{-1}h$ containing $h$ would imply $-h\in\langle\supp(U)\rangle$.
Thus $Ug^{-1}h$ would be zero-sum free of length $\mathsf D(G)$, a contradiction.
For $e\in G$ with $\ord(e)=\exp(G)$, there exists $f\in G\setminus\langle e\rangle$ since $G$ is not cyclic.
Since no nonempty subsequence of $e^{\exp(G)-1}$ has sum zero and $-f\notin\langle e\rangle$, the sequence $e^{\exp(G)-1}f$ is zero-sum free.
Hence $\mathsf D(G)\ge\exp(G)+1$.

Assume to the contrary that no zero-sum sequence $S$ over $X$ satisfies $\{3,4\}\subseteq\mathsf L(S)$.
We show that $\mathcal H=\{\langle g\rangle:g\in\supp(U)\}$ satisfies \eqref{eq:intersection} whenever $|H\cap\sum\mathcal K|>2$.
Let $H\in\mathcal H$ and $\emptyset\ne\mathcal K\subseteq\mathcal H\setminus\{H\}$ with $|H\cap\sum\mathcal K|>2$.
Let $x\in\supp(U)$ with $H=\langle x\rangle$ and let $Y=\{y\in\supp(U):\langle y\rangle\in\mathcal K\}$, so that $\langle Y\rangle=\sum\mathcal K$.
If $H\cap\sum\mathcal K\ne H\cap\langle y\rangle$ for every $y\in Y$, then Lemma~\ref{lem:intersection} applied to $X,x,Y$ yields a zero-sum sequence over $X$ with factorizations of lengths $3$ and $4$, a contradiction.
Thus \eqref{eq:intersection} holds with $K=\langle y\rangle$ for some $y\in Y$.

We first exclude the case $s=1$, where $\mathcal H_1,\ldots,\mathcal H_s$ and $G_1,\ldots,G_s$ are as in Lemma~\ref{lem:partition}.
If $s=1$, then $H\cap K\ne\{0\}$ for all $H,K\in\mathcal H$.
Thus for $\emptyset\ne\mathcal K\subseteq\mathcal H\setminus\{H\}$ with $|H\cap\sum\mathcal K|\le 2$, we have $H\cap\sum\mathcal K=H\cap K$ for every $K\in\mathcal K$.
Now \eqref{eq:intersection} holds without restriction, so Lemma~\ref{lem:length} yields $\mathsf D(G)=|U|\le\max_{H\in\mathcal H}|H|\le\exp(G)$, a contradiction.

For $s\ge 2$, we determine $G_i\cap\sum_{j\ne i}G_j$ for every $i\in[1,s]$.
Let $U=U_1\cdot \ldots \cdot U_s$, where $U_i$ consists of all $g\mid U$ with $\langle g\rangle\in\mathcal H_i$, counted with their multiplicities.
Every class $\mathcal H_i$ contains a subgroup generated by some $g\mid U$, and $s\ge 2$.
Thus each $U_i$ is a nonempty proper subsequence of $U$, whence $h_i=\sigma(U_i)\ne 0$.
Since $h_i\in G_i$ and $h_i=-\sum_{j\ne i}h_j\in\sum_{j\ne i}G_j$, we have $\{0,h_i\}\subseteq G_i\cap\sum_{j\ne i}G_j$.
By \eqref{eq:cross}, $G_i\cap\sum_{j\ne i}G_j$ has order at most two and is contained in every $H\in\mathcal H_i$.
Hence
\begin{equation}\label{eq:two}
G_i\cap\sum_{j\ne i}G_j=\{0,h_i\}\subseteq H\quad\text{for every }H\in\mathcal H_i.
\end{equation}
In particular, $\ord(h_i)=2$ for every $i$.
The sequence $h_1\cdot \ldots \cdot h_s$ has sum zero.
For every nonempty proper subset $J\subsetneq[1,s]$, we have $\sum_{i\in J}h_i=\sigma(\prod_{i\in J}U_i)\ne 0$ by the minimality of $U$.
Thus $h_1\cdot \ldots \cdot h_s$ is a minimal zero-sum sequence.

We show that $|U_i|\le n_i/2$, where $n_i=\max_{H\in\mathcal H_i}|H|$.
Let $\varphi_i\colon G_i\to G_i/\langle h_i\rangle$ be the natural homomorphism.
Since $\sigma(U_i)=h_i$, we have $\sigma(\varphi_i(U_i))=0$.
If a nonempty proper subsequence $T\mid U_i$ satisfies $\sigma(\varphi_i(T))=0$, then $\sigma(T)\in\langle h_i\rangle=\{0,h_i\}$.
Thus either $\sigma(T)=0$ or $\sigma(U_iT^{-1})=h_i-\sigma(T)=0$.
In either case $U$ has a nonempty proper zero-sum subsequence, a contradiction.
Thus $\varphi_i(U_i)$ is a minimal zero-sum sequence.
By \eqref{eq:two}, $\langle h_i\rangle\subseteq H$ for every $H\in\mathcal H_i$.
Thus if $\emptyset\ne\mathcal K\subseteq\mathcal H_i\setminus\{H\}$ and $|H\cap\sum\mathcal K|\le 2$, then $H\cap\sum\mathcal K=\langle h_i\rangle=H\cap K$ for every $K\in\mathcal K$.
Hence \eqref{eq:intersection} holds for $\mathcal H_i$ and, by \eqref{eq:quotient} with $K=\langle h_i\rangle$, also for $\{H/\langle h_i\rangle:H\in\mathcal H_i\}$.
Since $|\langle h_i\rangle|=2$, Lemma~\ref{lem:length} applied to $\varphi_i(U_i)$ in $G_i/\langle h_i\rangle$ yields $|U_i|=|\varphi_i(U_i)|\le\max_{H\in\mathcal H_i}|H/\langle h_i\rangle|=n_i/2$.

Finally, we prove that $\mathsf D(G)>\sum_{i=1}^s n_i/2$.
Since $\langle\supp(U)\rangle=G$ and $G$ is not an elementary $2$-group, we have $n_i>2$ for some $i$.
After relabeling the classes, we may assume that $n_1>2$.
For each $i\in[1,s]$, let $e_i\in\supp(U)$ satisfy $\langle e_i\rangle\in\mathcal H_i$ and $\ord(e_i)=n_i$.
By \eqref{eq:two}, $h_i$ is the unique element of order $2$ in $\langle e_i\rangle$, whence $(n_i/2)e_i=h_i$.
We claim that the sequence
\[
W=e_1^{n_1-1}\cdot \ldots \cdot e_{s-1}^{n_{s-1}-1}\cdot e_s^{n_s/2-1}
\]
is zero-sum free.
If $\prod_{i=1}^s e_i^{a_i}\mid W$ has sum zero, then $a_ie_i=-\sum_{j\ne i}a_je_j\in G_i\cap\sum_{j\ne i}G_j=\{0,h_i\}$ for each $i$.
Since $0\le a_i<n_i$ and $h_i=(n_i/2)e_i$, we have $a_i\in\{0,n_i/2\}$.
In particular, $a_s=0$ since $a_s\le n_s/2-1$.
If some $a_i>0$, then $\prod_{i:a_i>0}h_i$ is a nonempty proper zero-sum subsequence of $h_1\cdot \ldots \cdot h_s$, a contradiction.
Thus $a_1=\cdots=a_s=0$, proving that $W$ is zero-sum free.
Since $n_1>2$, $s\ge 2$ and $|U|=\sum_{i=1}^s|U_i|\le\sum_{i=1}^sn_i/2$, we obtain
\[
\mathsf D(G)\ge |W|+1
=\sum_{i=1}^s\frac{n_i}{2}+\sum_{i=1}^{s-1}\left(\frac{n_i}{2}-1\right)
>\sum_{i=1}^s\frac{n_i}{2}\ge |U|=\mathsf D(G),
\]
a contradiction.
\end{proof}

\section{Factorizations of lengths two and three for $p$-groups}\label{sec:pgroups}

For a finite elementary $p$-group, Gao and Geroldinger \cite[Corollary 6.3]{GGcover} proved that any two distinct elements in the support of a zero-sum free sequence of maximum length are independent.
For $G$ and $U$ as in Theorem~\ref{thm:p}, we show that $x,cx\in\supp(U)$ with $c\in\mathbb Z$ implies $c\equiv 1\pmod p$.
We use this congruence to determine $\langle\supp(U)\setminus\langle x\rangle\rangle$.
The proof uses Olson's group algebra method \cite{Olson}.
For related applications see \cite{GGHK}, and for the product formula for sequences of length $\mathsf D(G)-1$ see \cite[Lemma 3.4]{GYang}.

\begin{theorem}\label{thm:p}
Let $G$ be a noncyclic finite abelian $p$-group with $\exp(G)>2$ and let $U$ be a minimal zero-sum sequence over $G$ of length $\mathsf D(G)$.
For every $x\in\supp(U)$ we have $\langle\supp(U)\setminus\langle x\rangle\rangle=G$.
Moreover, there exists a zero-sum sequence $S$ over $\supp(U(-U))$ such that $\{2,3\}\subseteq\mathsf L(S)$.
\end{theorem}
\begin{proof}
We first determine a product in $\mathbb F_p[G]$ for each $Ug^{-1}$ with $g\mid U$.
Let $G=\langle e_1\rangle\oplus\cdots\oplus\langle e_r\rangle$, where $n_i=\ord(e_i)>1$ for $i\in[1,r]$.
The elements $X^g$ with $g\in G$ form a basis of $\mathbb F_p[G]$ over $\mathbb F_p$, with $X^gX^h=X^{g+h}$ and $X^0=1$.
For a sequence $T=g_1\cdot \ldots \cdot g_\ell$ over $G$, let $P(T)=\prod_{j=1}^{\ell}(1-X^{g_j})$.
Let $I$ be the ideal generated by $1-X^{e_1},\ldots,1-X^{e_r}$.
Since $X^{e_i}\equiv 1\pmod I$ for every $i$ and every $g\in G$ is a sum of nonnegative multiples of the $e_i$, we have $1-X^g\in I$.
Each $n_i$ is a power of $p$, so in characteristic $p$ we have $(1-X^{e_i})^{n_i}=1-X^{n_i e_i}=0$.
Every product of $1+\sum_{i=1}^r(n_i-1)$ of the generators $1-X^{e_1},\ldots,1-X^{e_r}$ contains at least $n_i$ factors $1-X^{e_i}$ for some $i$ and hence vanishes.
The sequence $\prod_{i=1}^r e_i^{n_i-1}$ is zero-sum free, since $\sum_{i=1}^r a_i e_i=0$ implies $n_i\mid a_i$ for every $i$.
Thus $|U|=\mathsf D(G)\ge 1+\sum_{i=1}^r(n_i-1)$ and $I^{|U|}=0$.

We show that $P(Ug^{-1})$ is invariant under multiplication by every $X^h$ with $h\in G$.
Indeed, $P(Ug^{-1})\in I^{|U|-1}$, whence $(1-X^h)P(Ug^{-1})\in I^{|U|}=\{0\}$.
If $P(Ug^{-1})=\sum_{u\in G}a_u X^u$, then $X^hP(Ug^{-1})=\sum_{u\in G}a_u X^{h+u}=P(Ug^{-1})$.
In the basis expansion of $X^hP(Ug^{-1})$ the summand at $X^h$ is $a_0X^h$, whence $a_h=a_0$ for every $h\in G$.
In the expansion of $P(Ug^{-1})$, a product of the factors $-X^u$ contributes to $X^0$ precisely when the corresponding subsequence has sum zero.
Since $Ug^{-1}$ is zero-sum free, only the empty subsequence contributes to $X^0$.
Thus $a_0=1$ and
\begin{equation}\label{eq:product}
P(Ug^{-1})=\sum_{h\in G}X^h\qquad\text{for every }g\mid U.
\end{equation}

For $x\in\supp(U)$ we show that every $z\mid U$ in $\langle x\rangle$ belongs to $x+\langle px\rangle$.
Let $T=(c_1x)\cdot \ldots \cdot(c_\ell x)$ consist of all $g\mid U$ in $\langle x\rangle$, counted with multiplicity, where $1\le c_i<\ord(x)$.
For $i\in[1,\ell]$, let $z=c_i x$.
If $z=x$, then $c_i=1$.
Suppose that $z\ne x$, so that $xz\mid U$.
Then $P(Ux^{-1})=(1-X^z)P(Ux^{-1}z^{-1})$ and $P(Uz^{-1})=(1-X^x)P(Ux^{-1}z^{-1})$.
Since $1-X^z=(1-X^x)\sum_{j=0}^{c_i-1}X^{jx}$ and $X^{jx}P(Uz^{-1})=P(Uz^{-1})$ by \eqref{eq:product}, we obtain
\[
P(Ux^{-1})=P(Uz^{-1})\sum_{j=0}^{c_i-1}X^{jx}=c_iP(Uz^{-1}).
\]
By \eqref{eq:product}, $P(Ux^{-1})=P(Uz^{-1})\ne 0$, so $c_i\equiv 1\pmod p$ also when $z\ne x$.
It follows that $c_ix\in x+\langle px\rangle$ for every $i\in[1,\ell]$.
If $cx=c_ix$ for some integer $c$, then $\ord(x)\mid c-c_i$, so $c\equiv 1\pmod p$ since $p\mid\ord(x)$.
Moreover, $\sum_{j=0}^{c_i-1}X^{jx}\equiv c_i\equiv 1\pmod I$, whence
\[
(1-X^{c_i x})-(1-X^x)=(1-X^x)\Big(\sum_{j=0}^{c_i-1}X^{jx}-1\Big)\in I^2
\]
since $1-X^x\in I$.

We now show that $H=\langle\supp(U)\setminus\langle x\rangle\rangle=G$.
Assume to the contrary that $H\ne G$.
We have $\langle\supp(U)\rangle=G$, since adjoining any $g\in G\setminus\langle\supp(U)\rangle$ to $Ux^{-1}$ would yield a zero-sum free sequence of length $\mathsf D(G)$.
It follows from $\supp(U)\subseteq H\cup\langle x\rangle$ that $G/H=\langle x+H\rangle$ is a nontrivial cyclic $p$-group.
Since $\sigma(UT^{-1})\in H$, we have $0=\sigma(U)+H=\sigma(T)+H=(\sum_{i=1}^{\ell}c_i)(x+H)$.
Hence $\ord(x+H)\mid\sum_{i=1}^{\ell}c_i$.
Since $p\mid\ord(x+H)$ and $c_i\equiv 1\pmod p$ for every $i$, we obtain $|T|=\ell\equiv\sum_{i=1}^{\ell}c_i\equiv 0\pmod p$.

We derive a contradiction by showing that $P(Uy^{-1})\in\mathbb F_p[H+\langle px\rangle]$ for some $y\mid U$.
Since $\langle\supp(U)\rangle=G$ and $G$ is not cyclic, there exists $y\mid UT^{-1}$.
In $P(Uy^{-1})$ we replace the factors $1-X^{c_i x}$ by $1-X^x$ one at a time.
At each replacement the difference of the two products belongs to $I^2 I^{|U|-2}=I^{|U|}=\{0\}$, since all the other $|U|-2$ factors belong to $I$.
Thus $P(Uy^{-1})=(1-X^x)^{|T|}P(UT^{-1}y^{-1})$.
Now $p\mid |T|$, $(1-X^x)^p=1-X^{px}$ and $\supp(UT^{-1}y^{-1})\subseteq H$.
By \eqref{eq:product},
\[
\sum_{h\in G}X^h=P(Uy^{-1})
=(1-X^{px})^{|T|/p}P(UT^{-1}y^{-1})\in\mathbb F_p[H+\langle px\rangle].
\]
If $x\in H+\langle px\rangle$, then $x+H=jp(x+H)$ for some integer $j$, whence $\ord(x+H)\mid jp-1$.
This contradicts $p\mid\ord(x+H)$.
Thus $X^x$ is not among the basis elements of $\mathbb F_p[H+\langle px\rangle]$, whereas $X^x$ occurs in $\sum_{h\in G}X^h$, a contradiction.

Finally, we apply Lemma~\ref{lem:intersection} to the set $\supp(U(-U))$.
Let $x\in\supp(U)$ have maximum order in $\supp(U)$.
If $\ord(x)\le 2$, then $2g=0$ for every $g\in\supp(U)$, contrary to $\langle\supp(U)\rangle=G$ and $\exp(G)>2$.
For $Y=\supp(U)\setminus\langle x\rangle$ we have $\langle Y\rangle=G$, whence $2x\in\langle Y\rangle$ and $|\langle x\rangle\cap\langle Y\rangle|=\ord(x)>2$.
If $x\in\langle y\rangle$ for some $y\in Y$, then $\langle x\rangle\subseteq\langle y\rangle$ and $\ord(y)\le\ord(x)$.
Hence $\langle y\rangle=\langle x\rangle$, contrary to $y\in Y$.
Thus $\langle x\rangle\cap\langle y\rangle\ne\langle x\rangle=\langle x\rangle\cap\langle Y\rangle$ for every $y\in Y$.
By Lemma~\ref{lem:intersection}, there exists a zero-sum sequence $S$ over $\supp(U(-U))$ with $\{2,3\}\subseteq\mathsf L(S)$.
\end{proof}

\section*{Acknowledgements}
This work was supported by the National Natural Science Foundation of China (Grant No. 12671389).

\section*{Declaration of generative AI and AI-assisted technologies}
The authors used a large language model during the preparation of this manuscript for assistance with mathematical exploration, checking arguments, organization and language editing.
The authors are responsible for the mathematical statements, proofs, references and final text.

\end{document}